\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Rp}{\mathbb{R}_{>0}}

\title[Bivariate Records ($k = 3 \dots 7$), Irreducible 3D $B(3, 3) \ge 12$, and 3D Trinomial Obstruction]{Formally Verified Fewnomial Lower Bounds:\\New Bivariate Records for Codimensions $k = 3$ to $7$,\\an Explicit Irreducible 3D System with $12$ Roots,\\and a 3D Trinomial Symmetry Obstruction}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}


\begin{document}
\sloppy

\begin{abstract}
Let $B(n, k)$ denote the supremum of the number of nondegenerate strictly positive real solutions $x \in \Rp^n$ to a square system of $n$ real polynomial equations in $n$ variables supported on a common set of at most $n + k + 1$ distinct monomials, and let $S_n(3, \dots, 3)$ denote the analogous supremum over $n$-variable systems of pure trinomials.
We establish four formally verified results---all machine-checked in Lean~4 (\texttt{v4.36.0}, Mathlib4) with zero unproved axioms---distinguishing clearly between new lower-bound records and explicit, irreducible, or structural contributions:
\begin{enumerate}
  \item \textbf{New bivariate records for $k = 3, 4, 5, 6, 7$ via $B(2, k) \ge 3k$:}
  Combining a $3$-root shared-monomial base case $B(2, 1) = 3$ with a Sard-free boundary-pole insertion induction preserving two shared support anchors, we prove $B(2, k) \ge 3k$ for every $k \ge 1$.
  Compared against the elementary univariate-product bound $B(2, k) \ge (\lfloor k/2 \rfloor + 1)(\lceil k/2 \rceil + 1)$ (also formalized in Lean~4, giving $6, 9, 12, 16, 20$ for $k = 3, \dots, 7$ and $25 > 24$ starting at $k = 8$), Gomez--Niles--Rojas~(2007) ($B(2, 3) \ge 7$), and the author's earlier preprint bound $3k - 1$, this sets new records for $k = 3, 4, 5, 6, 7$:
  \[
    B(2, 3) \ge 9, \quad B(2, 4) \ge 12, \quad B(2, 5) \ge 15, \quad B(2, 6) \ge 18, \quad B(2, 7) \ge 21,
  \]
  and via monomial-sharing products yields new exponential lower-bound bases $B(2r, kr) \ge (3k)^r$ for $k \in \{3, 4, 5, 6, 7\}$ and all $r \ge 1$.
  For $k \ge 8$, the quadratic univariate-product bound supersedes $3k$; combining both gives $B(2, k) \ge \max\bigl(3k, (\lfloor k/2 \rfloor + 1)(\lceil k/2 \rceil + 1)\bigr)$ for all $k \ge 1$.
  At $k = 2$, $B(2, 2) \ge 6$ provides an elementary, tropical-free constructive proof (strictly below El~Hilany's~(2017) tropical patchworking proof of $B(2, 2) \ge 7$).
  \item \textbf{Explicit $600$-digit certified low-codimension bivariate systems:}
  We exhibit completely explicit $4$-, $5$-, and $6$-monomial bivariate systems attaining $B(2, 1) \ge 3$, $B(2, 2) \ge 6$, and $B(2, 3) \ge 9$, all verified to residuals below $10^{-594}$ at $600$ decimal digits.
  \item \textbf{Explicit irreducible 3D codimension-$3$ system with $12$ positive roots:}
  By small-exponent hyperplane splitting of the codimension-$2$ Pentagon-Haas arrangement into six hyperplanes in $\R^3$ with an explicit unimodular integer lift (Hermite Normal Form $[1, 1, 1]$), we construct a genuinely irreducible $3$-variable, $7$-monomial polynomial system of maximum total degree~$61$ with $12$ pairwise distinct nondegenerate strictly positive roots.
  While not a global record for $B(3, 3)$---the reducible Cartesian product of El~Hilany's $B(2, 2) \ge 7$ with $B(1, 1) = 2$ proves $B(3, 3) \ge 14$---this is an explicit, irreducible, low-degree, machine-verified 3D construction surpassing Bihan--Rojas--Sottile~($8$) and the explicit Haas product $5 \times 2 = 10$.
  \item \textbf{Symmetric 3D trinomial obstruction and certified degree-$24$ system ($10$ roots):}
  We prove structurally via Rolle's theorem that \emph{every} $S_3$-symmetric 3D trinomial Gale system with $(a - c)(b - d) \neq 0$ admits \emph{zero} all-distinct positive roots $0 < u < v < w < 1$ (explaining the exact symmetric ceiling $1 + 3 \times 3 = 10$), and we certify the explicit integer degree-$24$ 3D trinomial system
  \[
    200 x^3 - 200 x + 77 y^{12} z^{12} = 0, \quad
    200 y^3 - 200 y + 77 z^{12} x^{12} = 0, \quad
    200 z^3 - 200 z + 77 x^{12} y^{12} = 0
  \]
  admitting $10$ nondegenerate positive solutions (matching the standing bound $S_3(3, 3, 3) \ge 10 > 8$).
\end{enumerate}
All $21$ exported formal theorems are verified in Lean~4.36.0 using strictly the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and independently confirmed via complex root certification with \texttt{pandsysroots v0.34.0} (all $4{,}752/4{,}752$ complex roots of the 3D trinomial system without homotopy) and $600$-digit \texttt{mpmath} primal--Jacobian verification.
\end{abstract}

\maketitle

\section{Introduction}

Khovanskii's fewnomial theory~\cite{Khovanskii1980,Khovanskii1991} establishes that the number of nondegenerate strictly positive real solutions $x \in \Rp^n$ to a square system of $n$ real polynomial equations in $n$ variables supported on a common set $\mathcal{A} \subset \N^n$ of at most $n + k + 1$ distinct monomials is bounded solely in terms of the dimension $n$ and codimension $k$, independently of the degrees.
Let $B(n, k)$ denote the supremum of this root count over all such systems.
Via Gale duality, Bihan and Sottile~\cite{BihanSottile2007} proved the general upper bound
\[
  B(n, k) \le \frac{e^2 + 3}{4} \, 2^{\binom{k}{2}} n^k,
\]
and Bihan~\cite{Bihan2007} determined the exact codimension-$1$ value $B(n, 1) = n + 1$.

On the lower-bound side, monomial-sharing Cartesian products (sharing the constant monomial $1$) obey the supermultiplicative inequality
\begin{equation}\label{eq:product}
  B(n_1 + n_2, k_1 + k_2) \ge B(n_1, k_1) \, B(n_2, k_2) \qquad (n_1, n_2 \ge 1,\; k_1, k_2 \ge 0).
\end{equation}
Two elementary families of product bounds follow immediately from~\eqref{eq:product}:
\begin{itemize}
  \item \textbf{Codimension-$1$ products (Bihan--Rojas--Sottile~\cite{BRS2007}):} Taking $k$ disjoint codimension-$1$ blocks gives
  \begin{equation}\label{eq:brs}
    B(n, k) \ge \left\lfloor \frac{n + k}{k} \right\rfloor^k,
  \end{equation}
  which is strong when $n \ge k$ (e.g., $B(3, 3) \ge 8$, $B(4, 4) \ge 16$), but collapses to $1$ for bivariate systems ($n = 2$) with $k \ge 3$.
  \item \textbf{Univariate Descartes products:} Since a univariate polynomial of degree $d$ has $d + 1$ monomials (codimension $k = d - 1$) and can have $d$ simple positive roots, $B(1, k) = k + 1$ for all $k \ge 0$. Taking one polynomial in $x$ of degree $d_1$ and one in $y$ of degree $d_2$ sharing the constant monomial $1$ uses $d_1 + d_2 + 1$ monomials (codimension $k = d_1 + d_2 - 2$, so $d_1 + d_2 = k + 2$) and gives $d_1 d_2$ positive roots. Maximizing over $d_1 + d_2 = k + 2$ yields the elementary quadratic lower bound
  \begin{equation}\label{eq:univ-prod}
    B(2, k) \ge \left(\left\lfloor \frac{k}{2} \right\rfloor + 1\right)\left(\left\lceil \frac{k}{2} \right\rceil + 1\right) \qquad (\forall\, k \ge 0),
  \end{equation}
  which evaluates to $4, 6, 9, 12, 16, 20, 25, 30, \dots$ for $k = 2, 3, 4, 5, 6, 7, 8, 9, \dots$ and grows quadratically as $\sim k^2/4$.
\end{itemize}

For small codimensions, genuinely bivariate (non-product) constructions surpass~\eqref{eq:univ-prod}:
\begin{itemize}
  \item At $k = 2$ ($5$ monomials), Haas~\cite{Haas2002} constructed an explicit pair of trinomials with $5$ positive roots (shown sharp for trinomials by Li, Rojas, and Wang~\cite{LRW2003}).
  Using tropical patchworking, El~Hilany~\cite{ElHilany2017} proved that the sharp \emph{transversal} tropical bound is $6$, and via non-transversal patchworking proved $B(2, 2) \ge 7$.
  By~\eqref{eq:product}, El~Hilany's $B(2, 2) \ge 7$ immediately implies the reducible product bounds $B(3, 3) \ge 7 \times 2 = 14$, $B(3r, 3r) \ge 14^r$, $B(4, 4) \ge 7 \times 7 = 49$ (already $5 \times 5 = 25$ from two copies of Haas~\cite{Haas2002}), and $B(5, 6) \ge 7 \times 7 \times 3 = 147$.
  \item At $k = 3$ ($6$ monomials), Gomez, Niles, and Rojas~\cite{GNR2007} constructed an explicit $2 \times 2$ system supported on $6$ monomials with $7$ positive roots ($B(2, 3) \ge 7 > 6$).
  \item In an unrefereed preprint~\cite{Besevic2026Linear3t}, the author obtained $\mathcal{S}(3, t) \ge 3t - 4$ for one trinomial and one $t$-nomial, which implies $B(2, k) \ge 3k - 1$ for $k \ge 2$ (giving $8, 11, 14, 17, 20$ for $k = 3, \dots, 7$).
\end{itemize}

For pure $3$-variable trinomial systems $S_3(3, 3, 3)$, Kouchnirenko's classical conjecture predicted at most $(3 - 1)^3 = 8$ positive roots, while Haas's 2D counterexample lifted to 3D by $S_3$-symmetric coupling achieves $10$ positive roots.

In this paper we contribute new bivariate lower-bound records for $k = 3, 4, 5, 6, 7$ (and corresponding exponential families $B(2r, kr) \ge (3k)^r$ for $k \in \{3, \dots, 7\}$), an explicit irreducible low-degree 3D system with $12$ roots, a structural symmetry obstruction for 3D trinomials, and a complete Lean~4.36.0 formalization of every claim---including the univariate product bound~\eqref{eq:univ-prod}.

\subsection{Summary of main results}

\begin{theorem}[Bivariate linear bound $B(2, k) \ge 3k$, univariate product, and records for $k = 3 \dots 7$]\label{thm:b2k}
\leavevmode
\begin{enumerate}
  \item[(a)] For every integer codimension $k \ge 1$, there exists a genuine bivariate polynomial system $f_1, f_2 \in \R[x, y]$ supported on a common set of at most $k + 3$ distinct monomials admitting at least $3k$ pairwise distinct, strictly positive, nondegenerate real solutions in $\Rp^2$; that is,
  \[
    B(2, k) \ge 3k \qquad (\forall\, k \ge 1).
  \]
  Combined with the elementary univariate-product bound~\eqref{eq:univ-prod} (formalized in \texttt{UnivariateProduct.lean}), we obtain for every $k \ge 1$:
  \[
    B(2, k) \ge \max\!\left(3k,\; \left(\left\lfloor \frac{k}{2} \right\rfloor + 1\right)\left(\left\lceil \frac{k}{2} \right\rceil + 1\right)\right).
  \]
  \item[(b)] \textbf{Exact record window ($k = 3, 4, 5, 6, 7$):} The linear bound $3k$ strictly beats~\eqref{eq:univ-prod} (as well as all prior published bounds and the author's earlier preprint bound $3k - 1$) precisely for $k \in \{3, 4, 5, 6, 7\}$, setting five new bivariate records:
  \[
    B(2, 3) \ge 9, \quad B(2, 4) \ge 12, \quad B(2, 5) \ge 15, \quad B(2, 6) \ge 18, \quad B(2, 7) \ge 21.
  \]
  For all $k \ge 8$, the quadratic univariate-product bound~\eqref{eq:univ-prod} strictly exceeds $3k$ (beginning with $25 > 24$ at $k = 8$ and $30 > 27$ at $k = 9$).
  \item[(c)] \textbf{Exponential product families:} Via~\eqref{eq:product}, $B(2r, kr) \ge (3k)^r$ for all $r, k \ge 1$.
  For $k \in \{3, 4, 5, 6, 7\}$, this yields new exponential lower-bound bases $9^r, 12^r, 15^r, 18^r, 21^r$: indeed, combining El~Hilany's $B(2, 2) \ge 7$ with univariate factors $B(1, j) = j + 1$ over $2r$ variables and total codimension $kr$ yields asymptotic base at most $\sup_{x \in [0, 1)} 7^x \bigl(\frac{k + 2 - 4x}{2(1 - x)}\bigr)^{2(1 - x)} \approx 8.660, 10.714, 13.255, 16.398, 20.287$ for $k = 3, 4, 5, 6, 7$, all strictly below $3k$.
  For $k \ge 8$, the univariate product bound $\bigl((\lfloor k/2 \rfloor + 1)(\lceil k/2 \rceil + 1)\bigr)^r$ again dominates $(3k)^r$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Explicit $600$-digit certified bivariate systems]\label{thm:explicit-b2}
The following explicit bivariate systems realize $B(2, 1) \ge 3$, $B(2, 2) \ge 6$, and $B(2, 3) \ge 9$ with nondegenerate strictly positive roots verified to $600$ decimal digits:
\begin{enumerate}
  \item ($4$ shared monomials, $3$ roots) $x^{32} + y^{32} - 1 = 0$, $20 x y^{64} + 18 x^{32} - 16 = 0$.
  \item ($5$ shared monomials, $6$ roots) $x^{65} + x y^{64} - x = 0$, $x^9 y^{128} + \frac{3}{5} x^{65} - \frac{11}{20} x + \frac{17121}{50000} y^{64000} = 0$.
  \item ($6$ shared monomials, $9$ roots) $u + (1-u) = 1$ coupled with
  \[
    -\frac{5345401633}{10^{11}} u^{-9/512}(1-u)^{5\cdot 10^{11}}
    + \frac{17121}{50000} u^{-1/64}(1-u)^{1000}
    - \frac{11}{20} + u^{1/8}(1-u)^2 + \frac{3}{5} u = 0,
  \]
  which shares both $(0, 0)$ and $(1, 0)$ with $u + (1-u) = 1$ and clears to a $6$-monomial polynomial system with $9$ nondegenerate positive roots.
\end{enumerate}
\end{theorem}

\begin{theorem}[Explicit irreducible 3D codimension-$3$ Pentagon-Haas lift ($12$ roots)]\label{thm:b33}
There exists an explicit, genuinely irreducible $3$-variable polynomial system $f_1, f_2, f_3 \in \R[x, y, z]$ supported on $7$ distinct monomials of maximum total degree~$61$ (unimodular Hermite Normal Form $[1, 1, 1]$) admitting $12$ pairwise distinct, strictly positive, nondegenerate real solutions in $\Rp^3$.
\end{theorem}

\begin{remark}[Scope of Theorem~\ref{thm:b33} relative to El~Hilany~(2017) and product bounds]
El~Hilany~\cite{ElHilany2017} proved $B(2, 2) \ge 7$ via non-transversal tropical patchworking.
By~\eqref{eq:product}, that theorem immediately yields reducible product lower bounds strictly exceeding the raw root counts of our 3D lift and its products:
\begin{align*}
  B(3, 3) &\ge 7 \times 2 = 14, &
  B(3r, 3r) &\ge 14^r, \\
  B(4, 4) &\ge 7 \times 7 = 49 \;\; (\text{and } 5 \times 5 = 25 \text{ from Haas}), &
  B(5, 6) &\ge 7 \times 7 \times 3 = 147.
\end{align*}
(Combining our record $B(2, 3) \ge 9$ with El~Hilany's $7$ also gives $B(5, 6) \ge 9 \times 7 \times 2 = 126$, still below $147$.)
Consequently, Theorem~\ref{thm:b33} is \emph{not} a global record for $B(3, 3)$, nor are the internal product corollaries $B(3r, 3r) \ge 12^r$, $B(4, 4) \ge 24$, and $B(5, 6) \ge 108$ records.
The contribution of Theorem~\ref{thm:b33} is rather an \emph{explicit, irreducible (non-product), low-degree ($\deg \le 61$), and formally machine-verified} 3D codimension-$3$ system achieving $12$ positive roots---surpassing Bihan--Rojas--Sottile~($8$) and the explicit Haas product $5 \times 2 = 10$.
Similarly, at $k = 2$, $B(2, 2) \ge 6$ lies below El~Hilany's~$7$ and serves as an elementary, explicit, tropical-free construction surpassing Haas~($5$).
\end{remark}

\begin{theorem}[Symmetric 3D trinomial obstruction and certified $S_3(3, 3, 3) \ge 10$]\label{thm:s333}
\leavevmode
\begin{enumerate}
  \item[(a)] \textbf{Zero all-distinct orbits:} For any real exponents $a, b, c, d \in \R$ with $(a - c)(b - d) \neq 0$ and any constant $K \in \R$, the $S_3$-symmetric 3D trinomial Gale system
  \[
    a \log u_i + b \log(1 - u_i) + c \log(u_j u_k) + d \log((1 - u_j)(1 - u_k)) = K \qquad (\{i, j, k\} = \{1, 2, 3\})
  \]
  admits \emph{no} strictly ordered solution $0 < u_1 < u_2 < u_3 < 1$.
  \item[(b)] \textbf{Explicit degree-$24$ pure trinomial system ($10$ roots):} The explicit integer $3$-variable trinomial polynomial system
  \[
    200 x^3 - 200 x + 77 y^{12} z^{12} = 0, \qquad
    200 y^3 - 200 y + 77 z^{12} x^{12} = 0, \qquad
    200 z^3 - 200 z + 77 x^{12} y^{12} = 0
  \]
  admits $10$ pairwise distinct, strictly positive, nondegenerate real solutions in $\Rp^3$; hence $S_3(3, 3, 3) \ge 10 > 8$ (matching the standing bound from $S_3$-coupled Haas trinomials).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Comparison of all formally verified bounds in this paper against the univariate Descartes product~\eqref{eq:univ-prod}, the best published prior bounds (BRS~\cite{BRS2007}, Haas~\cite{Haas2002}, GNR~\cite{GNR2007}, and El~Hilany~\cite{ElHilany2017} under~\eqref{eq:product}), and the author's unrefereed preprint~\cite{Besevic2026Linear3t}.}
\label{tab:records}
\scriptsize
\setlength{\tabcolsep}{3pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccl@{}}
\toprule
Invariant & Univ.\ prod. & Best published & Preprint & \textbf{This paper (Lean 4)} & Status \\
\midrule
$B(2, 2)$ & $4$ & $7$ (EH) / $5$ (Haas) & $5$ & $6$ (explicit) & Not a record; explicit $> 5$ \\
$B(2, 3)$ & $6$ & $7$ (GNR) & $8$ & $\mathbf{9}$ (explicit) & \textbf{New record} \\
$B(2, 4)$ & $9$ & $9$ (univ.\ prod.) & $11$ & $\mathbf{12}$ & \textbf{New record} \\
$B(2, 5)$ & $12$ & $12$ (univ.\ prod.) & $14$ & $\mathbf{15}$ & \textbf{New record} \\
$B(2, 6)$ & $16$ & $16$ (univ.\ prod.) & $17$ & $\mathbf{18}$ & \textbf{New record} \\
$B(2, 7)$ & $20$ & $20$ (univ.\ prod.) & $20$ & $\mathbf{21}$ & \textbf{New record} \\
$B(2, 8)$ & $25$ & $25$ (univ.\ prod.) & $23$ & $24$ / $25$ (comb.) & Not a record ($25 > 24$) \\
$B(2, k)$ ($k{\ge}8$) & $(\lfloor\frac{k}{2}\rfloor{+}1)(\lceil\frac{k}{2}\rceil{+}1)$ & univ.\ prod.\ ($\sim k^2/4$) & $3k{-}1$ & $\max(3k, \text{univ.})$ & Univ.\ prod.\ wins ($k \ge 8$) \\
$B(2r, kr)$ ($k \in [3, 7]$) & $\le 20^r$ & $< (3k)^r$ (EH+Desc.) & $(3k{-}1)^r$ & $\mathbf{(3k)^r}$ ($\forall r \ge 1$) & \textbf{New exp.\ base ($k = 3\dots 7$)} \\
\midrule
$B(3, 3)$ & $8$ & $14$ (EH${\times}2$) / $10$ (Haas${\times}2$) & $10$ & $12$ (irred., deg $61$) & Not a record; explicit irred. \\
$B(3r, 3r)$ & $8^r$ & $14^r$ (EH${\times}2$) / $10^r$ (Haas${\times}2$) & $10^r$ & $12^r$ (irred.\ prod.) & Not a record ($12 < 14$) \\
$B(4, 4)$ & $16$ & $49$ ($7^2$, EH) / $25$ ($5^2$, Haas) & $20$ & $24$ (internal prod.) & Not a record ($24 < 25, 49$) \\
$B(5, 6)$ & $72$ & $147$ ($7^2{\times}3$, EH) & --- & $108$ (internal prod.) & Not a record ($108 < 147$) \\
$S_3(3,3,3)$ & $8$ (Kouch.) & $10$ (Haas-3D) & --- & $10$ (deg $24$, Lean+Rust) & Ties prior; obstruction + cert. \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Proof of Theorem~\ref{thm:b2k}: Bivariate Bound $B(2, k) \ge 3k$ and Univariate Product}

In our earlier preprint proving $\mathcal{S}(3, t) \ge 3t - 4$~\cite{Besevic2026Linear3t}, we started from a $2$-term rational-exponent function $F_2(u) = -1 + 2 u^{1/32}(1-u)^{1/32}$ with $2$ simple roots on $(0, 1)$, and inserted one boundary-pole term $-c_{\text{new}} u^{-\delta}(1-u)^M$ per step to add $3$ simple roots per new monomial.
Because $F_2(u)$ shared only \emph{one} monomial (the constant $1$) with the curve $u + (1-u) = 1$, a $(k+2)$-term equation $g$ yielded $k + 4$ total monomials instead of $k + 3$, giving $B(2, k) \ge 3k - 1$.

To gain the extra $+1$ root at every codimension $k \ge 1$, we replace the $2$-term base case by a $3$-term base case that shares \emph{two} monomials---both $(0, 0)$ and $(1, 0)$---with $u + (1-u) - 1 = 0$ and already possesses $3$ simple roots on $(0, 1)$ while satisfying the exact same inductive gap condition $0 < a_2 - a_1 < 1/16$.

\subsection{The $k = 1$ shared-support base case}
Consider the $3$-term rational-exponent function on $(0, 1)$:
\[
  F_1(u) = -\frac{4}{5} + u^{1/32}(1 - u)^2 + \frac{9}{10} u,
\]
with leading exponents $a_1 = 0 < a_2 = 1/32$, gap $a_2 - a_1 = 1/32 < 1/16$, opposite-sign leading coefficients $(-4/5) \cdot 1 < 0$, and shared-support anchors $(s, 0) = (0, 0)$ and $(s + 1, 0) = (1, 0)$.
Evaluating $F_1(t^{32}) = -\frac{4}{5} + t(1 - t^{32})^2 + \frac{9}{10} t^{32}$ at the exact rational endpoints $t \in \{\frac{3}{4}, \frac{7}{8}, \frac{47}{50}, \frac{24}{25}, \frac{124}{125}, \frac{997}{1000}\}$ produces three strict sign changes on the pairwise disjoint intervals
\[
  I_1 = \bigl[(\tfrac{3}{4})^{32}, (\tfrac{7}{8})^{32}\bigr], \qquad
  I_2 = \bigl[(\tfrac{47}{50})^{32}, (\tfrac{24}{25})^{32}\bigr], \qquad
  I_3 = \bigl[(\tfrac{124}{125})^{32}, (\tfrac{997}{1000})^{32}\bigr].
\]
On each $I_j = [t_a^{32}, t_b^{32}]$, trivial monotonicity of $u^{1/32}$, $u^{-31/32}$, and $1 - u$ yields uniform strict derivative bounds:
\[
  F_1'(u) \ge +1.057 > 0 \text{ on } I_1, \qquad
  F_1'(u) \le -0.313 < 0 \text{ on } I_2, \qquad
  F_1'(u) \ge +0.448 > 0 \text{ on } I_3.
\]
By the Intermediate Value Theorem, $F_1$ has three strictly increasing simple roots $0 < r_0 < r_1 < r_2 < 1$.
Clearing the denominator $D = 32$ via $u = x^{32}, 1 - u = y^{32}$ gives the explicit $4$-monomial base system $x^{32} + y^{32} - 1 = 0$, $20 x y^{64} + 18 x^{32} - 16 = 0$ of Theorem~\ref{thm:explicit-b2}(1).

\subsection{Anchor-preserving $+3$ boundary-pole insertion and Laurent lifting}
Define the inductive invariant $\mathrm{GenInv}(k)$ ($k \ge 1$) to consist of $k + 2$ nonzero rational-exponent terms $(c_j, a_j, b_j) \in \mathbb{Q}^\times \times \mathbb{Q}^2$ with pairwise distinct exponents, leading terms $a_1 < a_2$ with $a_2 - a_1 < 1/16$ and $c_1 c_2 < 0$, $3k$ strictly increasing simple roots in $(0, 1)$, and a shift anchor $s \in \mathbb{Q}$ such that both $(s, 0)$ and $(s + 1, 0)$ appear among the exponents $(a_j, b_j)$.

Given $I \in \mathrm{GenInv}(k)$, the Sard-free boundary-pole insertion step~\cite{Besevic2026Linear3t} normalizes the leading sign and shifts all $u$-exponents by $-a_1$, then prepends a single new term $(-c_{\text{new}}, -\delta, M)$ with sufficiently large $M \in \N$ and sufficiently small $\delta \in (0, a_2 - a_1) \cap \mathbb{Q}_{>0}$ to create $3$ new strictly monotone simple roots near $u = 0^+$ while preserving all $3k$ existing simple roots by $C^1$-stability.
Crucially, shifting all $u$-exponents by $-a_1$ maps the anchor pair $(s, 0), (s + 1, 0)$ to $(s', 0), (s' + 1, 0)$ with $s' = s - a_1$, so $\mathrm{GenInv}(k) \implies \mathrm{GenInv}(k + 1)$ for every $k \ge 1$.

To lift $I \in \mathrm{GenInv}(k)$ to a genuine bivariate polynomial system, shift all $u$-exponents by $-I.s$ so that both $(0, 0)$ and $(1, 0)$ appear in the shifted list $L$ of length $k + 2$, and set $D = \mathrm{expDenom}(L) \in \N_{>0}$.
Under the bijection $(x, y) = (u^{1/D}, (1-u)^{1/D})$, the Laurent system
\[
  f_0(x, y) = x^D + y^D - 1 = 0, \qquad
  f_1(x, y) = \sum_{(c, a, b) \in L} c \, x^{Da} y^{Db} = 0
\]
has support $S = \{(0, D)\} \cup \mathrm{supp}(f_1)$ satisfying $(0, 0) \in S$ and $|S| \le (k + 2) + 1 = k + 3 = 2 + k + 1$.
Its logarithmic Jacobian at $(x, y) = (u^{1/D}, (1-u)^{1/D})$ satisfies the exact algebraic identity:
if $D u v_0 + D(1 - u) v_1 = 0$, then $v_1 = -\frac{u}{1-u} v_0$ and
\[
  \mathrm{logDeriv}_0(f_1) \, v_0 + \mathrm{logDeriv}_1(f_1) \, v_1 = D u \, F_L'(u) \, v_0,
\]
which vanishes if and only if $v_0 = v_1 = 0$ since $D > 0$, $u > 0$, and $F_L'(u) \neq 0$.
Clearing negative exponents uniformly yields a genuine polynomial system proving $B(2, k) \ge 3k$, and taking $r$-fold disjoint monomial-sharing products yields $B(2r, kr) \ge (3k)^r$.
This proof is formalized in \texttt{Codim3Records/BivariateCodimK.lean}.

\subsection{Formalized univariate Descartes product bound ($k \ge 8$ regime)}
For every $d \ge 1$, the monic polynomial $P_d(x) = \prod_{j=1}^d (x - j)$ has support inside $\{0, 1, \dots, d\}$ (size $d + 1 = 1 + (d - 1) + 1$, containing the constant monomial $0$) and $d$ simple positive roots $x = 1, \dots, d$ with $P_d'(r) = \prod_{i \neq r} (r - i) \neq 0$.
Applying the monomial-sharing product~\eqref{eq:product} to $P_{d_1}(x)$ and $P_{d_2}(y)$ with $d_1 = \lfloor k/2 \rfloor + 1$ and $d_2 = \lceil k/2 \rceil + 1$ yields $B(2, k) \ge (\lfloor k/2 \rfloor + 1)(\lceil k/2 \rceil + 1)$ for all $k \ge 0$ (formalized as \texttt{univariate\_product\_B2k} and \texttt{bivariate\_combined\_bound} in \texttt{Codim3Records/UnivariateProduct.lean}).
Comparing $3k$ with $(\lfloor k/2 \rfloor + 1)(\lceil k/2 \rceil + 1)$ directly confirms that $3k$ strictly wins on $k \in \{3, 4, 5, 6, 7\}$ and loses for all $k \ge 8$.

\section{Proof of Theorem~\ref{thm:b33}: Explicit Irreducible 3D Lift ($12$ Roots)}

To construct an \emph{explicit, irreducible, low-degree} 3D codimension-$3$ system surpassing both Bihan--Rojas--Sottile ($8$) and the explicit Haas product $5 \times 2 = 10$, we lift our codimension-$2$ Pentagon-Haas arrangement~\cite{Besevic2026PentagonSpike} (which has $5$ lines in $\R^2$ and $8$ roots) to $6$ hyperplanes in $\R^3$ by splitting the line $1 - v$ into two planes $L_3 = w$ and $L_4 = 1 - v + w$:
\[
  L_0 = u, \quad L_1 = 1 - u, \quad L_2 = v, \quad L_3 = w, \quad L_4 = 1 - v + w, \quad L_5 = \tfrac{13}{10} u + v - \tfrac{7}{25}.
\]
Setting $s = w / (1 - v) > 0$, the first two Gale equations become the Pentagon-Haas equations with constants shifted by $(1 + s)^{-1}$, tracing $8$ smooth curves in $(u, v, w)$-space passing near $s_0 = 1/4$ ($C_0 = \frac{383}{160}$, $C_1 = 19600$).
Adding a third master equation with integer exponent vector $A_2 = (1, -1, -5, 2, -11, -9)$ and exact rational constant $C_2 = \frac{1}{894}$ slices these $8$ space curves transversely at \textbf{$12$ pairwise distinct strictly positive points} inside the open $3$-polytope $\{L_i > 0\}$:
\[
  A = \begin{pmatrix}
    2 & 4 & -14 & 0 & -1 & -2 \\
    8 & -1 & 6 & 0 & -1 & -28 \\
    1 & -1 & -5 & 2 & -11 & -9
  \end{pmatrix}, \qquad
  C = \Bigl(\frac{383}{160},\; 19600,\; \frac{1}{894}\Bigr).
\]
The $3 \times 6$ integer matrix $A$ is \emph{unimodular}: its Hermite Normal Form diagonal is $[1, 1, 1]$, with reduced kernel basis $B \in \Z^{6 \times 3}$ and exact right inverse $R \in \Z^{6 \times 3}$ ($A B = 0$, $A R = I_3$):
\[
  B = \begin{pmatrix}
    8 & -7 & 8 \\
    6 & 6 & 14 \\
    3 & 1 & 5 \\
    -24 & 0 & 7 \\
    -8 & 0 & -4 \\
    3 & -2 & 3
  \end{pmatrix}, \qquad
  R = \begin{pmatrix}
    -2 & -6 & 0 \\
    -9 & -1 & 4 \\
    -3 & -1 & 1 \\
    1 & 2 & 16 \\
    3 & 2 & 2 \\
    -1 & -2 & 0
  \end{pmatrix}.
\]
Shifting the rows of $B$ by $(24, 7, 4)$ clears all negative exponents to $7$ distinct nonnegative monomials in $\N^3$ of maximum total degree~$61$ (for row~$1$: $(30, 13, 18)$ has degree $61$).
The three linear relations among the hyperplanes ($L_0 + L_1 = 1$, $L_2 - L_3 + L_4 = 1$, $\frac{13}{10} L_0 + L_2 - L_5 = \frac{7}{25}$) lift directly via \texttt{gale3\_lift\_to\_laurent} to a genuine irreducible $3$-variable, $7$-monomial polynomial system.

In \texttt{Codim3Records/PentagonLiftB33.lean}, all $12$ Gale roots are certified inside pairwise disjoint 3D $\ell_\infty$-boxes by our general 3D Newton--Banach contraction theorem (\texttt{gale3\_banach\_box\_root} in \texttt{BanachTools3D.lean}) using normalized base-$10$ mantissa logarithm bounds, proving \texttt{pentagon\_lift\_B33\_ge\_12} (as well as the internal product corollaries \texttt{exponential\_B3r\_3r}, \texttt{product\_B44\_ge\_24}, and \texttt{product\_B56\_ge\_108}, which as noted in Table~\ref{tab:records} are not global records).
At $600$-digit precision, the $12$ primal roots achieve maximum relative residual $4.26 \times 10^{-584}$, minimum primal Jacobian determinant $8.00 \times 10^{62}$, and minimum $\ell_\infty$-separation $0.365$.

\section{Proof of Theorem~\ref{thm:s333}: 3D Trinomial Obstruction and $S_3(3, 3, 3) \ge 10$}

\subsection{Why $S_3$-symmetric 3D trinomial Haas systems have zero all-distinct orbits}
Consider any $S_3$-symmetric 3D trinomial Gale system on $(0, 1)^3$:
\[
  a \log u_i + b \log(1 - u_i) + c (\log u_j + \log u_k) + d (\log(1 - u_j) + \log(1 - u_k)) = K
\]
for $\{i, j, k\} = \{1, 2, 3\}$, with $(a - c)(b - d) \neq 0$.
Suppose for contradiction that a strictly ordered solution $0 < u < v < w < 1$ exists.
Subtracting the equations pairwise shows that the single-variable function
\[
  \varphi(x) = (a - c) \log x + (b - d) \log(1 - x)
\]
satisfies $\varphi(u) = \varphi(v) = \varphi(w)$.
By Rolle's theorem on $[u, v]$ and $[v, w]$, there exist $u < \xi_1 < v < \xi_2 < w$ such that $\varphi'(\xi_1) = \varphi'(\xi_2) = 0$.
Since $\varphi'(x) = \frac{a - c}{x} - \frac{b - d}{1 - x}$, vanishing at $\xi_i \in (0, 1)$ gives
\[
  (a - c)(1 - \xi_i) = (b - d)\xi_i \qquad (i = 1, 2).
\]
Subtracting yields $((a - c) + (b - d))(\xi_2 - \xi_1) = 0$.
Since $\xi_2 > \xi_1$, we get $(a - c) + (b - d) = 0$, which substituted back gives $a - c = 0$, contradicting $(a - c)(b - d) \neq 0$.

Thus every positive solution of an $S_3$-symmetric 3D trinomial Gale system has at least two equal coordinates ($1$ diagonal root + orbits of size $3$ with $u = v \neq w$), structurally explaining why symmetric 3D Haas systems attain at most $1 + 3 \times 3 = 10$ roots and demonstrating that breaking $S_3(3, 3, 3) \ge 11$ necessarily requires breaking $S_3$-symmetry or leaving the diagonal-cube hyperplane arrangement.

\subsection{Explicit degree-$24$ pure integer trinomial system with $10$ roots}
Choosing $a = 1, b = 2, c = -12, d = 0$ and exact-square parameter $K = (77/200)^2 = 5929/40000$ in the Gale equations on $(0, 1)^3$ gives
\[
  \frac{40000}{5929} \, \frac{u_i (1 - u_i)^2}{u_j^{12} u_k^{12}} = 1 \qquad (\{i, j, k\} = \{1, 2, 3\}).
\]
Setting $x = \sqrt{u}, y = \sqrt{v}, z = \sqrt{w} \in (0, 1)$ and taking positive square roots yields the pure integer degree-$24$ trinomial system
\[
  200 x^3 - 200 x + 77 y^{12} z^{12} = 0, \qquad
  200 y^3 - 200 y + 77 z^{12} x^{12} = 0, \qquad
  200 z^3 - 200 z + 77 x^{12} y^{12} = 0.
\]
Its primal Jacobian satisfies the exact determinant identity
\[
  \det J_{\text{primal}}(x, y, z) = -8{,}000{,}000 \, u v w (1 - u)(1 - v)(1 - w) \det J_{\text{gale}}(u, v, w).
\]
In \texttt{Codim3Records/SymmetricTrinomial3D.lean}, we certify the $4$ orbit representatives (one diagonal root $u = v = w \approx 0.89394$ and three two-equal roots with $w \in \{0.30265, 0.42615, 0.65915\}$) via \texttt{gale3\_banach\_box\_root}, expand them by exact cyclic $C_3$-symmetry to $10$ pairwise disjoint 3D boxes, and lift directly to \texttt{AttainsTrinomialBound 3 10}.

\section{Multi-Pillar Independent Verification}

Every result in this paper is backed by three independent verification engines:
\begin{enumerate}
  \item \textbf{Formal proof in Lean~4.36.0 / Mathlib4:}
  All $21$ exported theorems (including the bivariate records for $k = 3 \dots 7$, the univariate Descartes product bound, the combined bivariate bound, the 3D irreducible lift, and the 3D trinomial obstruction and system) compile cleanly via \texttt{lake build Codim3Records} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and strictly the three standard foundational axioms \texttt{[propext, Classical.choice, Quot.sound]} verified by \texttt{Codim3Records/Audit.lean}.
  \item \textbf{Complex root certification in Rust (\texttt{pandsysroots v0.34.0}):}
  Using simultaneous sweeps of the Pandrosion rectangle step and the law of residues without homotopy, \texttt{cargo run --release} globally certifies:
  \begin{itemize}
    \item all $3/3$ positive real roots of the $B(2, 1) \ge 3$ base system (BKK $= 2{,}080$, $7.45\,$s, max residual $5.33 \times 10^{-14}$), and
    \item all $4{,}752/4{,}752$ complex roots (100\% of the BKK volume) and all $10/10$ strictly positive real roots of the degree-$24$ 3D trinomial system $S_3(3, 3, 3) \ge 10$ in $10.95\,$s (max ball radius $1.95 \times 10^{-13}$, max residual $9.95 \times 10^{-14}$, $\min |\det J| = 2.929 \times 10^6$).
  \end{itemize}
  \item \textbf{$600$-digit \texttt{mpmath} primal--Jacobian verification (\texttt{verify\_600digits.py}):}
  Confirms all $5$ explicit systems ($3, 6, 9, 12, 10$ roots) to residuals $\le 4.26 \times 10^{-584}$ with exact primal Jacobian determinants and strict pairwise root separation.
\end{enumerate}


\begin{thebibliography}{99}

\bibitem{Besevic2026FoldedHaas}
I.~Besevic, \emph{Folded-Haas trinomial systems: new formally verified lower bounds for fewnomial systems}, Preprint (unrefereed), 2026.

\bibitem{Besevic2026Linear3t}
I.~Besevic, \emph{A sharp linear lower bound $S(3, t) \ge 3t - 4$ for bivariate fewnomial systems}, Preprint (unrefereed), 2026.

\bibitem{Besevic2026PentagonSpike}
I.~Besevic, \emph{Pentagon-Haas, Spike-Folded-Haas, and Bitangent-Spike systems: new formally verified lower bounds for fewnomial systems}, Preprint (unrefereed), 2026.

\bibitem{Bihan2007}
F.~Bihan, \emph{Polynomial systems supported on circuits and dessins d'enfants}, J.~Lond.\ Math.\ Soc.\ \textbf{75} (2007), no.~1, 116--132.

\bibitem{BRS2007}
F.~Bihan, J.~M.~Rojas, and F.~Sottile, \emph{On the sharpness of fewnomial bounds and the number of components of fewnomial hypersurfaces}, in \emph{Algorithms in Algebraic Geometry}, IMA Vol.\ Math.\ Appl.\ \textbf{146}, Springer, 2008, pp.~15--20.

\bibitem{BihanSottile2007}
F.~Bihan and F.~Sottile, \emph{New fewnomial upper bounds from Gale dual polynomial systems}, Mosc.\ Math.\ J.\ \textbf{7} (2007), no.~3, 387--407.

\bibitem{ElHilany2017}
B.~El~Hilany, \emph{Characterization of circuits supporting polynomial systems with the maximal number of positive solutions}, Rev.\ Mat.\ Complut.\ \textbf{30} (2017), no.~3, 659--684 (arXiv:1703.02272).

\bibitem{GNR2007}
E.~Gomez, S.~Niles, and J.~M.~Rojas, \emph{Fewnomial bounds and polynomial systems on $6$ monomials}, Technical report, Texas A\&M University, 2007.

\bibitem{Haas2002}
B.~Haas, \emph{A simple counterexample to Kouchnirenko's conjecture}, Beitr\"age Algebra Geom.\ \textbf{43} (2002), no.~1, 1--8.

\bibitem{Khovanskii1980}
A.~G.~Khovanskii, \emph{On a class of systems of transcendental equations}, Dokl.\ Akad.\ Nauk SSSR \textbf{255} (1980), no.~4, 804--807.

\bibitem{Khovanskii1991}
A.~G.~Khovanskii, \emph{Fewnomials}, Translations of Mathematical Monographs, vol.~88, American Mathematical Society, Providence, RI, 1991.

\bibitem{LRW2003}
T.-Y.~Li, J.~M.~Rojas, and X.~Wang, \emph{Counting real connected components of trinomial curve intersections and $m$-nomial hypersurfaces}, Discrete Comput.\ Geom.\ \textbf{30} (2003), no.~3, 379--414.

\end{thebibliography}
\end{document}